\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{{}^{\top}}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Rot}{Rot}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\ran}{ran}
\newcommand{\cH}{\mathcal H}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\nF}[1]{\|#1\|_{\mathrm F}}
\newcommand{\As}{A_{\mathrm s}}
\newcommand{\Lo}{L_0}
\newcommand{\Ll}{L_{\mathrm{lin}}}
\newcommand{\Lf}{L_{\mathrm{full}}}

\title{Diagonal Latent Predictors\\Beyond Reversible Dynamics}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A joint-embedding world model with a full linear predictor determines the embedding at best up to a rotation. A diagonal predictor is known to remove this freedom for reversible normal dynamics without actions, if the persistences are distinct and no nonlinear feature enters the best embedding. We study it for linear normal dynamics $z'=Az+Ba+e$ that need not be reversible and that has actions which are independent of the state. Among linear encoders the best coordinates are the eigenvectors of the symmetric part of $A$, and compared with a full matrix a diagonal predictor loses exactly the squared Frobenius norm of the antisymmetric part of $A$. For whitened embeddings we give an exact condition under which the best encoders are linear. For normal $A$ it says that the smallest absolute real part of an eigenvalue exceeds the largest squared absolute value. A linear action term in the predictor keeps recovery wherever it holds without an action term or with a nonlinear one. A nonlinear action term can create recovery and can also destroy it. If the embeddings of consecutive states are required to be jointly normal, all encoders that keep the state are linear if and only if no direction is in the kernel of both $A$ and $A\T$. If there is such a direction and the action term is nonlinear, a nonlinear encoder can be strictly better than every linear one.
\end{abstract}

\section{Introduction}

A joint-embedding world model \cite{lecun} predicts the next embedding from the current one. With a full matrix as the predictor and whitened embeddings, the embedding is determined at best up to a rotation \cite{fast}. In \cite{resolve} it is shown that a \emph{diagonal} predictor removes this freedom for reversible normal dynamics with independent factors of distinct persistence: each coordinate of the best embedding is one factor up to sign, provided no nonlinear feature enters the best embedding. A constraint on consecutive embeddings ensures this for every spectrum, and whitening alone ensures it only for some. Non-reversible dynamics with actions is named there as future work. Experiments in \cite[Appendix D.8]{resolve} with a normal process whose matrix has the diagonal entries $0.95$ and $0.5$ and the antisymmetric part $\pm c$, $c\le0.3$, still find the coordinate axes almost perfectly. Theorem \ref{thm:lin} explains this for linear encoders. We treat it for linear normal dynamics, with actions that are independent of the state.

\paragraph{Results.} Let $\As=(A+A\T)/2$.
\begin{itemize}
\item \emph{Selected coordinates} (Theorem \ref{thm:lin}). Among linear encoders the best coordinates are the eigenvectors of $\As$, with or without an action in the loss. In general they are not the modes of $A$.
\item \emph{Whitened embeddings} (Theorem \ref{thm:white}). The best encoders are linear if and only if the smallest absolute eigenvalue of $\As$ exceeds the largest eigenvalue of an explicit linear map on symmetric matrices. For a rotation by the angle $\theta$ with the contraction $r$ this reads $|\cos\theta|>r$.
\item \emph{Actions} (Theorem \ref{thm:act}). A linear action term never hurts recovery. A nonlinear one can make recovery possible and can also destroy it.
\item \emph{Jointly normal pairs} (Theorems \ref{thm:pair} and \ref{thm:nonl}). Under the constraint of \cite{resolve} every encoder that keeps the state is linear if and only if $\ker A\cap\ker A\T=\{0\}$. This includes all invertible $A$, whatever the spectrum.
\end{itemize}

\paragraph{Previous work.} The diagonal predictor, the reversible case, the best linear coordinates for any stationary pair (Proposition 7 (i)), the constraint on pairs and the lemma on normal polynomials are in \cite{resolve}. The proofs of Theorems \ref{thm:white} and \ref{thm:pair} follow its arguments, with the symmetrized transition operator in place of the transition operator and with singular values in place of eigenvalues. Linear eigenvectors of a symmetrized lag matrix are standard in blind source separation and slow feature analysis, see \cite{blaschke}. A linear action term for reversible diagonal dynamics and a full linear predictor is in \cite[Theorem 7]{fast}: nonlinear features get no credit from it, with an exact condition for recovery. Recovery up to a rotation with predictors that are not diagonal is shown in \cite[Theorem 1]{controlled} and \cite[Theorem 4.1]{majepa} for dynamics that need not be reversible, in the first case also for actions that depend on the state. Both need a condition on the spectrum, and in the second the action selects the matrix $A$ instead of adding a term. They do not treat the choice of coordinates.

\section{Setting}

Let $z\sim N(0,I_n)$ and $z'=Az+Ba+e$ with independent $z,a,e$, $z'\sim N(0,I_n)$ and $\|A\|<1$ for the spectral norm. Another nonsingular stationary covariance is reduced to this one by whitening the state. The condition $\|A\|<1$ then says that the covariance of $Ba+e$ is positive definite. It excludes, for example, a position and a velocity where only the velocity is driven by noise. By Cram\'er's theorem $u=Ba-\E Ba$ and $e$ are normal. Let $\Gamma=\Cov(u)$, so $AA\T+\Gamma+\Cov(e)=I$, and let $\sigma_1,\dots,\sigma_n$ be the eigenvalues of $\As$.

An encoder $h:\R^n\to\R^n$ is \emph{whitened} if $\E h(z)=0$ and $\Cov h(z)=I$. The loss is $\E|h(z')-Ph(z)-b(a)|^2$, minimized over diagonal $P$ and over $b$ in one of three classes:
\begin{itemize}
\item $\Lo$: $b=0$,
\item $\Ll$: $b$ is an affine function of $Ba$,
\item $\Lf$: $b$ is any square-integrable function.
\end{itemize}
An \emph{eigenbasis map} is $h(z)=Qz$ where the rows of $Q$ are an orthonormal eigenbasis of $\As$. We say that the state is \emph{recovered} if the minimizers of the loss are exactly the eigenbasis maps. If $\As$ has a multiple eigenvalue, this leaves a rotation in its eigenspace.

\paragraph{Operators.} Let $Tf(z)=\E[f(z')\mid z]$ with the adjoint $T^*$, and $S=(T+T^*)/2$. Let $Uf=\E[f(z'')\mid z'=\cdot\,]$, where $z'$ and $z''$ share the action and are otherwise independent. So $(z',z'')$ is normal with the cross-covariance $\Gamma$, and $\E\bigl|\E[f(z')\mid a]\bigr|^2=\inner f{Uf}$. All these operators are considered on functions of mean zero. They preserve the space $\cH_k$ of Hermite polynomials of degree $k\ge1$, which we identify with the symmetric $k$-tensors. On $\cH_1$, $S$ acts as $\As$ and $U$ as $\Gamma$. On $\cH_k$, $T$ acts as the $k$-th tensor power of $A\T$, $\|T\|\le\|A\|^k$ and $\|U\|\le\|\Gamma\|^k$. So $T$ and $S$ are compact, and $U$ is compact if $\|\Gamma\|<1$.

Let $R_j=\inner{h_j}{Th_j}=\inner{h_j}{Sh_j}$ and $B_h=\E[h(z)z\T]$. Since $z$ and $a$ are independent,
\begin{equation}\label{eq:loss}
\Lo=n-\sum_jR_j^2,\qquad\Lf=\Lo-\sum_j\inner{h_j}{Uh_j},\qquad\Ll=\Lo-\tr(B_h\Gamma B_h\T),
\end{equation}
where the last formula holds because the best affine prediction of $h_j(z')$ from $u$ uses only the part of $h_j$ of degree 1. In all three cases the best $P$ has the diagonal entries $R_j$.

\section{Linear encoders}

\begin{theorem}\label{thm:lin}
Among the maps $h(z)=Qz$ with an orthogonal $Q$ the minimizers of $\Lo$, $\Ll$ and $\Lf$ are exactly the eigenbasis maps. They are unique up to order and signs if and only if the $\sigma_i$ are distinct. The minimum of $\Lo$ is $n-\nF{\As}^2$. With a full matrix in place of $P$ it is $n-\nF A^2$, which is smaller by $\nF{(A-A\T)/2}^2$.
\end{theorem}
\begin{proof}
For $h=Qz$ with the rows $q_j$ the action terms in \eqref{eq:loss} are both $\tr\Gamma$. We have $R_j=q_j\T\As q_j$ and $\sum_jR_j^2\le\sum_j|\As q_j|^2=\nF{\As}^2$, with equality if and only if every $q_j$ is an eigenvector. A full matrix gives $n-\nF{QAQ\T}^2$, and $\nF A^2=\nF{\As}^2+\nF{(A-A\T)/2}^2$.
\end{proof}

The part without actions follows from \cite[Proposition 7 (i)]{resolve}. For $A=\begin{pmatrix}r_1&c\\-c&r_2\end{pmatrix}$ with $r_1\ne r_2$ the coordinate axes are selected for every $c$. For $A=r\Rot(\theta)$ every orthonormal basis is equally good.

\section{Whitened embeddings}

\begin{lemma}\label{lem:M}
Let $M$ be the supremum of $|\inner f{Sf}|$ over normalized $f$ of mean zero that are orthogonal to all linear functions. Then $M$ is the largest eigenvalue of the map $X\mapsto(AXA\T+A\T XA)/2$ on symmetric matrices. For $A\ne0$ it is attained, and only by polynomials of degree 2. In operator norms
\[
\max\bigl(\|\As\|^2,\max|\lambda(A)|^2\bigr)\le M\le\|A\|^2 .
\]
\end{lemma}
\begin{proof}
For a real matrix $B$ let $w(B)=\max|\inner t{Bt}|$ over complex unit vectors $t$.

(i) $w(A\otimes B)\le\|A\|\,w(B)$. We may assume $\|A\|=1$. Dilate $A$ to a unitary matrix $D$ on a larger space. Then $D\otimes B$ is unitarily equivalent to a direct sum of matrices $e^{i\phi}B$, and $A\otimes B$ is a compression of it. So for a normalized $f\in\cH_k$, $k\ge2$, $|\inner f{Sf}|=|\inner f{Tf}|\le w(A^{\otimes k})\le\|A\|^{k-2}w(A\otimes A)$.

(ii) Write a unit vector $t$ as a matrix $X=\sum_is_iu_iv_i^*$ by the singular value decomposition. As $A$ is real,
\[
|\inner X{AXA\T}|\le\sum_{i,j}s_is_j|u_i^*Au_j|\,|v_i^*Av_j|\le\tfrac12\bigl(\inner P{APA\T}+\inner R{ARA\T}\bigr),
\]
with $P=\sum_is_iu_iu_i^*$ and $R=\sum_is_iv_iv_i^*$, since $v_i^*Av_j$ and $\overline{v_i}{}^*A\overline{v_j}$ have the same absolute value. $P$ and $R$ are positive semidefinite with the Frobenius norm of $X$. So $w(A\otimes A)$ is at most the largest eigenvalue of the self-adjoint map $F(X)=(AXA\T+A\T XA)/2$ on Hermitian matrices. $F$ preserves the cone of positive semidefinite matrices. So its norm is an eigenvalue with an eigenvector $P\ge0$, $P\ne0$. $F$ is real, so $\re P$ is an eigenvector too, and it is symmetric, positive semidefinite and not 0. On symmetric matrices $F$ is the action of $S$ on $\cH_2$.

\emph{Bounds.} $M\le\|A\|^2$ is clear. The matrix $X=qq\T$ with a unit vector $q$ gives $M\ge(q\T\As q)^2$. For a unit eigenvector $c$ of $A$ with the eigenvalue $\lambda$ the real symmetric matrix $cc^*+\bar cc\T$ gives $M\ge|\lambda|^2$, since $Acc^*A\T=|\lambda|^2cc^*$. In particular $M>0$ for $A\ne0$: if all eigenvalues of $A$ are 0, then $A$ is not skew-symmetric and $\As\ne0$. So by (i), (ii) and $\|A\|<1$ the value $M$ is attained in degree 2 and in no function with a part of higher degree.
\end{proof}

\begin{theorem}\label{thm:white}
Over all whitened encoders $\Lo$ has a minimizer. The minimizers are exactly the eigenbasis maps if and only if $\min_i|\sigma_i|>M$. If $\min_i|\sigma_i|=M$ they are minimizers, but there are others as well, and if $\min_i|\sigma_i|<M$ no eigenbasis map is a minimizer. If $A$ is normal, then $M=\max|\lambda|^2$ and the condition is
\[
\min|\re\lambda|>\max|\lambda|^2 .
\]
\end{theorem}
\begin{proof}
If $A=0$, all whitened encoders have the same loss, $M=0$, and the statement holds. Let $A\ne0$, let $V$ be the span of the $h_j$ and $P_V$ the orthogonal projection onto it. Then $\sum_jR_j^2\le\sum_j\|Sh_j\|^2=\tr(P_VS^2)$, which is at most the sum of the $n$ largest eigenvalues of $S^2$. The first inequality is an equality if and only if every $h_j$ is an eigenfunction of $S$. The bound is attained, as $S$ is compact and self-adjoint.

If $\min_i|\sigma_i|>M$, the $n$ largest eigenvalues of $S^2$ are the $\sigma_i^2$, and their eigenspace is $\cH_1$. So $h=Qz$, and Theorem \ref{thm:lin} applies. If $\min_i|\sigma_i|\le M$, let $f\in\cH_2$ be a normalized eigenfunction for $M$. Putting $f$ in place of the coordinate with the smallest $|\sigma_i|$ changes $\sum_jR_j^2$ by $M^2-\min_i\sigma_i^2\ge0$.

For a normal $A$ we have $\|A\|=\max|\lambda|$, so the bounds in Lemma \ref{lem:M} agree, and the eigenvalues of $\As$ are the numbers $\re\lambda$.
\end{proof}

For symmetric $A>0$ this is \cite[Proposition 2]{resolve}, stated there for distinct eigenvalues.

\paragraph{Examples.}
\begin{itemize}
\item Let $A=r\Rot(\theta)$ with $0<r<1$. The condition is $|\cos\theta|>r$. If $|\cos\theta|<r$, at least one coordinate of every best encoder is a quadratic function of the state, for instance $(|z|^2-2)/2$, since $r^2$ is then the largest absolute eigenvalue of $S$ and occurs only in degree 2. With a full matrix $P$ the minimizers are the maps $Qz$ with orthogonal $Q$, for every $\theta$: the loss is at least $n-\tr(P_VT^*T)$, $T^*T$ is $r^{2k}$ on $\cH_k$, and so the bound is smallest only for $V=\cH_1$, where it is attained.
\item Let $A=\begin{pmatrix}0&c\\0&0\end{pmatrix}$ with $0<c<1$. Then $\sigma=\pm c/2$ and $M=c^2/2$. So the state is recovered for every $c$, although $A$ is singular.
\item If $\As$ is singular, the condition fails, also for invertible $A$.
\end{itemize}

\section{Actions in the predictor}

\begin{theorem}\label{thm:act}
Let $\|\Gamma\|<1$.
\begin{enumerate}
\item[(a)] If $A$ is symmetric and commutes with $\Gamma$, with the common eigenvalues $(\rho_i,\gamma_i)$, the minimizers of $\Lf$ over whitened encoders are exactly the eigenbasis maps if and only if
\[
\min_i(\rho_i^2+\gamma_i)>\max_i(\rho_i^4+\gamma_i^2).
\]
\item[(b)] If $A$ is normal and $\Gamma=\gamma I$, this holds if and only if $\min(\re\lambda)^2+\gamma>\max|\lambda|^4+\gamma^2$.
\item[(c)] For every $A$ and $\Gamma$: if the eigenbasis maps are the only minimizers of $\Lo$, or the only minimizers of $\Lf$, over whitened encoders, they are the only minimizers of $\Ll$.
\end{enumerate}
\end{theorem}
\begin{proof}
By \eqref{eq:loss} $n-\Lf=\sum_j\bigl(R_j^2+\inner{h_j}{Uh_j}\bigr)\le\tr\bigl(P_V(S^2+U)\bigr)$, with equality if and only if all $h_j$ are eigenfunctions of $S$.

(a) In the common eigenbasis $S^2+U$ is diagonal on products of Hermite polynomials, with the eigenvalue $\prod_i\rho_i^{2k_i}+\prod_i\gamma_i^{k_i}$ for the degrees $k_i$. If the total degree is at least 2, choose two of the factors, with the indices $i$ and $j$. The eigenvalue is at most $\rho_i^2\rho_j^2+\gamma_i\gamma_j\le\max_i(\rho_i^4+\gamma_i^2)$, and this value is attained by the polynomial of degree 2 in one coordinate. If the condition holds, the $n$ largest eigenvalues belong to $\cH_1$, and the maximum is attained only for $V=\cH_1$ and eigenfunctions $h_j$ of $S$. If it fails, put the polynomial of degree 2 in the maximizing coordinate in place of the minimizing coordinate. This is an eigenfunction of $S$, and the sum does not decrease.

(b) $U=\gamma^k$ on $\cH_k$, and $S^2\le\max|\lambda|^{2k}$ there, with equality for the largest eigenvalue if $k=2$, by Lemma \ref{lem:M}. The argument is the same.

(c) $h$ is whitened, so $B_h\T B_h\le I$ and $\tr(B_h\Gamma B_h\T)\le\tr\Gamma$, with equality for $h=Qz$. So $\Ll\ge\Lo-\tr\Gamma$. Also $\Ll\ge\Lf$, since the class of action terms is smaller. Both are equalities for $h=Qz$. So a minimizer of $\Ll$ is a minimizer of $\Lo$ in the first case and of $\Lf$ in the second, and the eigenbasis maps are minimizers of $\Ll$.
\end{proof}

In (a) let $\rho=(0.5,0.5)$ and $\gamma=(0.7,0)$. The state is recovered without the action term, as $0.5>0.25$, and not with a nonlinear one, as $0.25<0.5525$: the square of a strongly actuated state is well explained by the action. For $\rho=(0.9,0.7)$ and $\gamma=(0,0.5)$ it is the other way round, as $0.7<0.81$ and $0.81>0.6561$. So in this model a linear action term is at least as safe as a nonlinear one.

\section{Normal embeddings}

Whitening can be replaced by the stronger requirement that $h(z)$ is exactly normal. This alone is not enough.

\begin{proposition}\label{prop:polar}
Let $A=r\Rot(\theta)$ with $0<r<1$. If $|\cos\theta|<0.5768\,r$, no linear map minimizes $\Lo$ over the encoders with $h(z)\sim N(0,I_2)$, even if $h$ is required to be bijective up to null sets.
\end{proposition}
\begin{proof}
Let $g(s)=\Phi^{-1}(1-e^{-s^2/2})$ and $h(z)=\bigl(g(|z|),\Phi^{-1}(\arg(z)/2\pi)\bigr)$ with $\arg$ in $(0,2\pi)$. The variable $X=|z|^2/2$ is exponential and independent of the uniform angle. So $h(z)\sim N(0,I_2)$, and $h$ is bijective up to null sets. $T$ commutes with rotations. On radial functions it acts as for $\theta=0$, as a positive operator, and $X-1$ is a normalized eigenfunction with the eigenvalue $r^2$. So $R_1\ge\kappa^2r^2$ with
\[
\kappa=\E[g(|z|)(X-1)]=\E[-N\log(1-\Phi(N))]=0.90320\ldots,\qquad N\sim N(0,1).
\]
So $\sum_jR_j^2\ge\kappa^4r^4$, while linear maps have $2r^2\cos^2\theta$, and $\kappa^2/\sqrt2>0.5768$. The value $\kappa^2\approx0.81577$ for this quantile map of an exponential variable is also in \cite[equation (17)]{fast}.
\end{proof}

\begin{theorem}[Jointly normal pairs]\label{thm:pair}
Let $h(z)\sim N(0,I_n)$, let $(h(z),h(z'))$ be jointly normal, and let $z$ be a function of $h(z)$ almost surely. Let $E=\ker A\cap\ker A\T$, let $x$ be the component of $z$ in $E$ and $y$ the component in $E^\perp$. Then
\begin{equation}\label{eq:form}
h(z)=Q\,(y,\psi(x;y))
\end{equation}
with an orthogonal $Q$, where $\psi$ is measurable, and for almost every $y$ the map $\psi(\cdot\,;y)$ preserves the standard normal law on $E$ and is injective up to null sets. Conversely all these maps satisfy the assumptions. So all such $h$ are linear if and only if $E=\{0\}$. In this case the minimizers of $\Lo$, $\Ll$ and $\Lf$ over this class are exactly the eigenbasis maps, for every spectrum. In general the minimum of $\Lo$ over this class is $n-\nF{\As}^2$.
\end{theorem}
\begin{proof}
Let $C=\E[h(z')h(z)\T]$. By normal regression, and as $z$ is a function of $h(z)$ and $z'$ the same function of $h(z')$, we have $Th=Ch$ and $T^*h=C\T h$.

\emph{Step 1.} The map $Wf=f\circ h$ is unitary on $L^2(N(0,I))$: it is isometric since $h$ preserves the law, and it is onto since $z$ is a function of $h(z)$. It carries the operator $T_C$ of the normal pair $(h(z),h(z'))$ to $T$. So $T$ and $T_C$ have the same singular values. The positive ones on functions of mean zero are the products, with at least one factor and with repetition, of positive singular values of $A$, respectively of $C$. All factors are below 1, for $C$ since $T$ and $T_C$ have the same norm on functions of mean zero. So the factors can be read off one after the other, each time as the largest value that is not yet explained by products of the earlier ones. Hence $A$ and $C$ have the same positive singular values, $m$ in number.

\emph{Step 2.} $T^*T(v\cdot h)=(CC\T v)\cdot h$ and $TT^*(v\cdot h)=(C\T Cv)\cdot h$. So for $v$ in $\ran C$ or in $\ran C\T$ the function $v\cdot h$ is a sum of eigenfunctions of $T^*T$ or of $TT^*$ with positive eigenvalues. These operators have a norm of at most $\|A\|^{2k}$ on $\cH_k$. So each such eigenfunction is a polynomial, and so is $v\cdot h$. A polynomial of a normal vector that is normal is affine \cite[Lemma 13]{resolve}. So $\Lambda=\{v\cdot h:v\in\ran C+\ran C\T\}$ consists of linear functions.

\emph{Step 3.} $T$ and $T^*$ map $\Lambda$ into itself, hence also its complement $\Lambda'$ in $\cH_1$. On $\Lambda$ the operator $T$ has $m$ positive singular values, as many as on $\cH_1$. So $T=T^*=0$ on $\Lambda'$, that is, $\Lambda'$ consists of functions $q\cdot x$ with $q\in E$. Conversely, let $v\cdot h\in\Lambda$ be a function $q\cdot x$. Then $C\T v=Cv=0$, so $v$ is orthogonal to $\ran C+\ran C\T$ and $v=0$. So $\Lambda\cap\{q\cdot x\}=\{0\}$, and by dimension $\Lambda'=\{q\cdot x:q\in E\}$. So $\Lambda$ is the set of linear functions of $y$.

\emph{Step 4.} So after a rotation $h=(y,g)$, where $g$ is standard normal and independent of $y$. Hence $g=\psi(x;y)$, and almost every slice preserves the normal law. Given $y$, $x$ is a function of $g$, so almost every slice is injective up to null sets.

\emph{Converse.} $Az$ depends only on $y$, and the component of $Az$ in $E$ is 0, as $A\T=0$ on $E$. So $x'$ is a function of $u+e$, and it is uncorrelated with $(z,y')$, hence independent of it. So $\psi(x;y)$ and $\psi(x';y')$ are standard normal and independent of each other and of $(y,y')$. Hence the pair is jointly normal. Given $y$, the conditional law of $x$ given $\psi(x;y)$ is a point mass for almost every $y$. So $x$ is a measurable function of $(y,\psi(x;y))$ almost surely, and $z$ is one of $h(z)$.

\emph{Consequences.} If $E\ne\{0\}$, there are nonlinear $\psi$, for example $x_1\mapsto x_1\sgn(|x_1|-c)$, $c>0$, with the other coordinates fixed. If $E=\{0\}$, Theorem \ref{thm:lin} gives the minimizers. In general $C=QAQ\T$, as only $y$ enters, and $R_j=C_{jj}$. So $\Lo$ takes the same values as on the linear maps.
\end{proof}

So without an action term nonlinear encoders can tie with linear ones in this class, but they cannot win. For invertible $A$ the linearity of $h$ can be seen more directly: $C$ is then invertible, and $Th_k=Ch_k$ for the part $h_k$ of degree $k$ gives $\|h_k\|\le\|C^{-1}\|\,\|A\|^k\|h_k\|$. So $h$ is a polynomial, and a normal one, hence linear.

\begin{theorem}[Nonlinear action term]\label{thm:nonl}
\begin{enumerate}
\item[(a)] Let $A=\begin{pmatrix}a_0&0\\0&0\end{pmatrix}$ with $0<|a_0|<1$, $\Gamma=\begin{pmatrix}p&s\\s&q\end{pmatrix}$ with $0\le p<1$ and $h(z)=(z_1,\sgn(z_1)z_2)$. This $h$ is in the class of Theorem \ref{thm:pair}, and $\Lf(h)$ minus the minimum of $\Lf$ over the linear maps is $q-V$ with
\[
V=\frac2\pi\Bigl(q\arcsin p+\frac{s^2}{\sqrt{1-p^2}}\Bigr).
\]
For $a_0=0.3$, $p=0.8$, $q=0.1$ and $s^2=0.08$ we have $V=0.1439\ldots>q$, so $h$ is strictly better than every linear map.
\item[(b)] The eigenbasis maps are minimizers over the class of Theorem \ref{thm:pair}, for every $A$, if the action term is affine, or if $(h(z'),Ba)$ is also required to be jointly normal. They are then the only minimizers if and only if $E\cap\ker\Gamma=\{0\}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) $E$ is the second axis, and the slices are $x\mapsto\pm x$. The eigenbasis maps are those with coordinates $\pm z_1$ and $\pm z_2$. $R=(a_0,0)$ for $h$ and for $h=z$, and $\inner{h_1}{Uh_1}=p$ for both. So only $\inner{h_2}{Uh_2}$ matters, which is $q$ for $h=z$. Let $(z',z'')$ have the cross-covariance $\Gamma$, $X=z_1'$, $Y=z_1''$ and $t^2=1-p^2$. Regression on $(X,Y)$ gives
\[
\E[z_2'z_2''\mid X,Y]=q+\frac{s^2p}{t^2}+\frac{s^2}{t^4}(Y-pX)(X-pY).
\]
With $\E\sgn(XY)=\frac2\pi\arcsin p$, $\E|XY|=\frac2\pi(t+p\arcsin p)$ and $\E[\sgn(XY)X^2]=\frac2\pi(\arcsin p+pt)$ we get
\[
\E[\sgn(XY)(Y-pX)(X-pY)]=(1+p^2)\E|XY|-2p\,\E[\sgn(XY)X^2]=\frac2\pi\bigl(t^3-pt^2\arcsin p\bigr).
\]
So the terms with $s^2p\arcsin p$ cancel, and $\inner{h_2}{Uh_2}=V$. In the example $\Cov(e)=I-AA\T-\Gamma$ is positive definite.

(b) If $(h(z'),Ba)$ is jointly normal, the best action term is affine and $\Lf=\Ll$. The gain $\tr(B_h\Gamma B_h\T)$ is at most $\tr\Gamma$, and $\Lo\ge n-\nF{\As}^2$ by Theorem \ref{thm:pair}, both with equality for eigenbasis maps. So these are minimizers. By Theorem \ref{thm:pair}, $B_h=Q\,\mathrm{diag}(I,B_2)$ with $B_2=\E[\psi x\T]$, since $\E[\psi\mid y]=0$. A minimizer needs $\tr(\Gamma_E(I-B_2\T B_2))=0$, where $\Gamma_E$ is the block of $\Gamma$ on $E$. If $E\cap\ker\Gamma=\{0\}$, then $\Gamma_E$ is positive definite, $B_2$ is orthogonal, $\psi=B_2x$ and $h$ is linear, and Theorem \ref{thm:lin} applies. Otherwise let $\psi$ be the identity except for a nonlinear change of one unit direction of $E\cap\ker\Gamma$ as above. The component of $z'$ in this direction is independent of the action and of the other components of $z'$, so all terms are unchanged, and $(h(z'),Ba)$ is jointly normal.
\end{proof}

\section{Numerical checks}

We checked the constants and the examples numerically, and Lemma \ref{lem:M} on small random matrices. The program is in the repository \url{https://github.com/ssenge/LAIF}, folder \texttt{laif/diagonal-predictor-irreversible-actions}.

\section{Scope}

The results concern population losses for linear normal dynamics with exact constraints. The action is independent of the state, so feedback policies are not covered, and the action term is added to the prediction. No network was trained. The condition $\|A\|<1$ is needed in Theorem \ref{thm:pair}: for $z'=z$ every map that preserves the normal law is allowed. Theorem \ref{thm:act} gives exact conditions for a nonlinear action term only in the cases (a) and (b). For encoders that are exactly normal, without the condition on pairs, we do not determine the minimizers.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from Anthropic, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}